\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Blackadar's (1985) Semiprojective Limit Question Solved for the Two-Sphere},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem*{maintheorem}{Main Theorem}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{\operatorname{t}}
\newcommand{\spec}{\operatorname{sp}}
\title[Semiprojective Limits and the Two-Sphere]{Blackadar's (1985) Semiprojective Limit Question Solved for the Two-Sphere}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25514123}{December 22, 2026, 05:38 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/NDOKJ.UYBPT}{mathpreprints.org/NDOKJ.UYBPT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 1985 Blackadar asked whether every separable $C^*$-algebra is an inductive limit of semiprojective $C^*$-algebras. The answer was unknown even for the algebra $C(S^2)$ of continuous functions on the two-sphere, a case singled out by Thiel in 2019. We prove that $C(S^2)$ is such a limit. For $\delta>0$ let $S_\delta$ be the universal unital $C^*$-algebra generated by the entries of a $2\times2$ projection $p$ with $\norm{p_{11}+p_{22}-1}\le\delta$. We show that $S_\delta$ is semiprojective whenever $0<\delta<1$ and $1/\delta$ is not an integer, and $C(S^2)$ is the limit of these soft spheres along surjections. The excluded values come from the fuzzy spheres: if $p_{11}+p_{22}-1$ is a scalar $c$ with $0<|c|<1$ in some representation, then $|c|=1/n$ for an integer $n$, and the fuzzy sphere $M_n$ realizes $c=1/n$. It follows that $C(X)$ is an inductive limit of semiprojective $C^*$-algebras for every finite simply connected two-dimensional CW complex $X$. The soft spheres are not exact, so for $C(S^2)$ they do not decide the nuclear form of Blackadar's question.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/NDOKJ.UYBPT}{mathpreprints.org/NDOKJ.UYBPT} and \href{https://github.com/david44hello/paper_blackadar_1985_semiprojective_two_sphere/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-22, 05:41 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25514123}{doi:10.5281/zenodo.25514123} (latest \href{https://doi.org/10.5281/zenodo.25514122}{25514122}) \textperiodcentered{} \href{https://github.com/david44hello/paper_blackadar_1985_semiprojective_two_sphere/tree/v1}{GitHub v1}
\item \textbf{2026-12-23, 02:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25549164}{doi:10.5281/zenodo.25549164} \textperiodcentered{} \href{https://github.com/david44hello/paper_blackadar_1985_semiprojective_two_sphere/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_blackadar_1985_semiprojective_two_sphere/tree/v2/lean} (11 compared theorems checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-22-000205&version=1}). All four parts of the Main Theorem (21 audited declarations in total) are proved using only Lean's three standard axioms (no step of this paper's own proofs is assumed, except the homotopy equivalence with a wedge in the simply connected case of~(c), which Lean takes from Wall's theorem rather than the paper's Hurewicz--Whitehead argument): parts~(a), (b), and~(d) (including construction of $S_\delta$, Wassermann's non-exactness of $C^*(F_2)$, the critical levels $1/n$, and part~(c) for finite wedges of circles and two-spheres, plus Lemma~\ref{lem:limit}, Theorem~4.2, and Propositions~4.3--4.4) are proved unconditionally with no outside result. Part~(c) for finite CW complexes with components homotopy equivalent to such wedges uses one published result passed as a theorem input (homotopy invariance of strong shape systems for separable $C^*$-algebras~\cite{Bla85,Thi19}), and its sentence for finite simply connected complexes of dimension at most two uses a second published input (Wall~1965, Proposition~3.3; both passed as theorem inputs, not formalized in Lean and not custom Lean axioms). Corollary~5.1 is also proved in \texttt{Paper/Lemmas.lean} (not among the 11 compared theorems) from Theorem~A of~\cite{CS} as a theorem input.}
\setcounter{footnote}{2}

\section{Introduction}

A separable $C^*$-algebra $A$ is \emph{semiprojective} if, for every $C^*$-algebra $C$, every increasing sequence $I_1\subseteq I_2\subseteq\cdots$ of closed ideals of $C$ with $I=\overline{\bigcup_n I_n}$, and every $*$-homomorphism $\sigma\colon A\to C/I$, there are $n$ and a $*$-homomorphism $\psi\colon A\to C/I_n$ that lifts $\sigma$. Semiprojective $C^*$-algebras are the noncommutative counterparts of absolute neighbourhood retracts. Every compact metrizable space is an inverse limit of such retracts, and Blackadar asked for the analogue \cite{Bla85}: \emph{is every separable $C^*$-algebra the limit of a sequence of semiprojective $C^*$-algebras?} Following \cite{Bla85,Thi19}, an algebra with this property is said to have a \emph{strong shape system}. The question remains open (see \cite[Problem LXXXVIII]{STW}). For commutative algebras it was open already for the two-sphere. Thiel proved that $C_0(\R^2)\otimes\mathcal K$ has a strong shape system and asked whether $C(S^2)$ has one \cite[Question 4.7]{Thi19}; see also \cite{CS}. We answer this question.

For a projection $p=(p_{ij})\in M_2(D)$ over a unital $C^*$-algebra $D$ put
\[
\mu(p)=p_{11}+p_{22}-1\in D .
\]
For $\delta\ge0$ let $S_\delta$ be the universal unital $C^*$-algebra generated by the entries of a projection $p\in M_2(S_\delta)$ subject to $\norm{\mu(p)}\le\delta$. We call $S_\delta$ a \emph{soft sphere}, because $S_0=C(S^2)$ (Lemma~\ref{lem:limit}).

\begin{maintheorem}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $0<\delta<1$ and $1/\delta\notin\Z$, then $S_\delta$ is semiprojective.
\item $C(S^2)$ is the inductive limit of the semiprojective algebras $S_{\delta_n}$, $\delta_n=1/(n+\frac12)$ with $n\ge1$, along surjections. In particular $C(S^2)$ has a strong shape system.
\item If $X$ is a finite CW complex, each of whose components is homotopy equivalent to a finite wedge of circles and two-spheres, then $C(X)$ has a strong shape system. This covers every finite simply connected two-dimensional CW complex.
\item For $\delta>0$ the algebra $S_\delta$ is not exact. In particular it is not nuclear.
\end{enumerate}
\end{maintheorem}

By a theorem of Enders \cite[Corollary 5.2.3]{End16} a semiprojective subhomogeneous $C^*$-algebra has topological dimension at most one. If infinitely many algebras in an inductive sequence with limit $C(S^2)$ were of this kind, then their images in $C(S^2)$ would have spectra of dimension at most one, and $S^2$ would be an inverse limit of such spaces, which is impossible. So the building blocks have to be large. Part (d) shows that they do not settle the second half of Blackadar's question, which asks for nuclear building blocks.

The analogous softening of the torus behaves differently. Exel's soft torus, generated by two unitaries with $\norm{uv-vu}\le\varepsilon$, is not semiprojective for $\varepsilon<2$. Enders and Shulman \cite[Section 6.4]{ES} attribute this result to the unpublished manuscript \cite{EndM}, which we have not seen. For the torus, the $q\times q$ clock and shift matrices with winding number $k$, $0<|k|<q/2$, give index obstructions at the levels $|e^{2\pi ik/q}-1|$, which are dense in $[0,2]$. For the sphere the critical levels are the numbers $1/n$, and there is room between them.

\smallskip
\emph{Idea of the proof.} There is a canonical flow $p\mapsto p_t$ on projections in $M_2(D)$ which moves $\mu(p)$ by unital completely positive maps. So $\norm{\mu(p_t)}$ never increases. If it takes the same value $\delta\in(0,1)$ at two different times, then some representation of the $C^*$-algebra generated by $1$ and the entries of $p$ has $\mu(p)=\pm\delta$ exactly, and then $1/\delta$ is an integer. A compactness argument gives a decrease that is uniform over all $C^*$-algebras $D$. To correct a lift modulo an ideal $I$, we run the flow with its speed multiplied by a quasicentral element of $I$. One such step improves the norm bound in the whole algebra and changes $p$ only slightly, and only inside $I$. A convergent sequence of steps gives an exact lift.

\section{Soft spheres}

Throughout, $D$ is a unital $C^*$-algebra, and $a\in D$ acts on $M_2(D)$ as $\operatorname{diag}(a,a)$. For $z\in M_2(D)$ put $\tr(z)=z_{11}+z_{22}$. This is a $D$-bimodule map, and $\mu(p)=\tr(p)-1$. If $p$ is a projection then $0\le \tr(p)\le 2$, so $-1\le\mu(p)\le1$, and $\mu(1-p)=-\mu(p)$.

The relations defining $S_\delta$ bound the generators and are preserved by products and unital $*$-homomorphisms. So $S_\delta$ exists. It is separable.

\begin{lemma}\label{lem:limit}
$S_0\cong C(S^2)$. If $\delta_1>\delta_2>\cdots\to0$, then the canonical maps $S_{\delta_n}\to S_{\delta_{n+1}}$ are surjective and $\varinjlim S_{\delta_n}\cong C(S^2)$. In particular $S_\delta\ne0$ for all $\delta\geq 0$.
\end{lemma}
\begin{proof}
Let $\mu(p)=0$ and write $p=\begin{psmallmatrix}a&b\\b^*&1-a\end{psmallmatrix}$. Then $p^2=p$ is equivalent to $ab=ba$ and $bb^*=b^*b=a-a^2$, with $a=a^*$. So $S_0$ is the universal commutative unital $C^*$-algebra on $a=a^*$ and $b$ with $|b|^2=a-a^2$, which is $C(S^2)$ since $\{(a,b)\in\R\times\C:|b|^2=a-a^2\}$ is a round two-sphere. The connecting maps send generators to generators, so they are surjective. Let $L$ be the limit. In $L$ the image of $p$ satisfies $\norm{\mu(p)}\le\delta_n$ for all $n$, so $\mu(p)=0$, and we get a unital map $S_0\to L$. The maps $S_{\delta_n}\to S_0$ are compatible and give $L\to S_0$. The two maps are inverse to each other on generators.
\end{proof}

\begin{lemma}[Critical levels]\label{lem:critical}
Let $K\neq0$ be a Hilbert space and let $p\in M_2(B(K))$ be a projection with $\mu(p)=c1$, where $c\in\R$ and $0<|c|<1$. Then $1/|c|$ is an integer. Conversely, for each $n\ge2$ there is a projection $p\in M_2(M_n(\C))$ with $\mu(p)=\frac1n1$.
\end{lemma}
\begin{proof}
Replacing $p$ by $1-p$ if necessary, let $c>0$. Write $2p-1=\begin{psmallmatrix}h&x\\x^*&k\end{psmallmatrix}$. Then $h+k=2\mu(p)=2c$, so $k=2c-h$. Now $(2p-1)^2=1$ says
\[
hx=x(h-2c),\qquad xx^*=1-h^2,\qquad x^*x=1-(2c-h)^2 .
\]
From $x^*x\ge0$ and $xx^*\geq0$ we get $\spec(h)\subseteq[2c-1,1]$. Suppose $\lambda\in\spec(h)$, and let $\xi_j$ be unit vectors with $\norm{(h-\lambda)\xi_j}\to0$.
Since $(h-2c)x^*=x^*h$, we have $(h-\lambda-2c)x^*\xi_j\to0$, while $\norm{x^*\xi_j}^2\to1-\lambda^2$. If $\lambda<1$, then $\lambda^2<1$ because $\lambda\ge2c-1>-1$, so $\lambda+2c\in\spec(h)$. As $\spec(h)$ is bounded and non-empty, it follows that $1\in\spec(h)$.
Similarly $(h-\lambda+2c)x\xi_j\to0$ and $\norm{x\xi_j}^2\to1-(2c-\lambda)^2$. This limit is nonzero unless $\lambda-2c=-1$, because $\lambda-2c\in[-1,1-2c]$. So $\lambda\in\spec(h)$ and $\lambda\neq2c-1$ imply $\lambda-2c\in\spec(h)$. Starting from $1$ and using boundedness, we find an integer $m\ge0$ with $1-2cm=2c-1$. So $c=1/(m+1)$.

For the converse let $c=1/n$, let $e_0,\dots,e_{n-1}$ be the standard basis of $\C^n$ and put $he_m=\lambda_me_m$ with $\lambda_m=1-2m/n$, and $xe_m=(1-(\lambda_m-2c)^2)^{1/2}e_{m+1}$ for $m<n-1$, $xe_{n-1}=0$. Since $\lambda_m-2c=\lambda_{m+1}$, $\lambda_0=1$ and $\lambda_{n-1}-2c=-1$, the three displayed identities hold. Then $u=\begin{psmallmatrix}h&x\\x^*&2c-h\end{psmallmatrix}$ is a self-adjoint unitary, and $p=(1+u)/2$ has $\mu(p)=c$.
\end{proof}

The representation on $\C^n$ in Lemma~\ref{lem:critical} is the fuzzy sphere: $p$ is the projection of $\C^2\otimes\C^n$ onto its $(n+1)$-dimensional irreducible $SU(2)$-summand. We will not use this.

\section{The flow}

Let $p\in M_2(D)$ be a projection and let $\tau\in D$ with $0\le\tau\le1$. For $q=q^*\in M_2(D)$ put $a_\tau(q)=\frac12\bigl(\tau\mu(q)+\mu(q)\tau\bigr)$, where $\mu(q)=\tr(q)-1$, and consider the equation
\begin{equation}\label{eq:flow}
\frac{d}{ds}q=F_\tau(q):=-\bigl(aq+qa-2qaq\bigr),\qquad a=a_\tau(q),\qquad q(0)=p .
\end{equation}

\begin{lemma}\label{lem:flow}
Equation \eqref{eq:flow} has a unique solution $q(s)$ for all $s\ge0$, and every $q(s)$ is a projection. The solution is natural: a unital $*$-homomorphism $\pi\colon D\to D'$ maps it to the solution for $\pi(p),\pi(\tau)$. Moreover $\norm{q(s)-p}\le s\norm{\tau}$, and if $\tau$ lies in a closed ideal $I$ of $D$, then $q(s)-p\in M_2(I)$.
\end{lemma}
\begin{proof}
The right-hand side is a polynomial in $q$, so there is a unique maximal solution, and it is self-adjoint because $q^*$ solves the same equation. Put $r=q^2-q$. Expanding $q'q+qq'-q'$ gives
\[
r'=-ar-ra+2qar+2raq ,
\]
a linear equation for $r$ with $r(0)=0$. So $r=0$ and $q(s)$ is a projection. It is bounded, so the solution exists for all $s\geq0$. Naturality follows from uniqueness. Because $q$ is a projection,
\[
F_\tau(q)=-\bigl[(1-q)aq+qa(1-q)\bigr],
\]
which has norm $\max\{\norm{(1-q)aq},\norm{qa(1-q)}\}\le\norm a\le\norm\tau$. This gives the norm estimate. If $\tau\in I$, then modulo $M_2(I)$ the constant $p$ solves \eqref{eq:flow}, so $q(s)-p\in M_2(I)$ by naturality and uniqueness.
\end{proof}

We write $p_t$ for the solution with $\tau=1$ at time $t$. If $\tau=\lambda$ is a scalar in $[0,1]$, then $q(s)=p_{\lambda s}$.

\begin{lemma}\label{lem:ucp}
Let $p\in M_2(D)$ be a projection and $\mu_t=\mu(p_t)$. For $b\in D$ put $\Psi_t(b)=\tr(p_tbp_t)=\sum_{i,k}(p_t)_{ki}^*\,b\,(p_t)_{ki}$ and $G_t=1+\mu_t$. Then $\Psi_t(1)=G_t$ and
\begin{equation}\label{eq:mu}
\mu_t'=2\Psi_t(\mu_t)-G_t\mu_t-\mu_tG_t .
\end{equation}
The function $t\mapsto\norm{\mu_t}$ is non-increasing. If $y_0\ge0$ and $y_t$ solves $y_t'=2\Psi_t(y_t)-G_ty_t-y_tG_t$, then
\begin{equation}\label{eq:duhamel}
y_t=W_{t,0}\,y_0\,W_{t,0}^*+2\int_0^tW_{t,r}\Psi_r(y_r)W_{t,r}^*\,dr\ \ge0,
\end{equation}
where $W_{t,r}\in D$ is the invertible solution of $\partial_tW_{t,r}=-G_tW_{t,r}$, $W_{r,r}=1$.
\end{lemma}
\begin{proof}
Applying $\tr$ to \eqref{eq:flow} with $\tau=1$, $a=\mu_t$, and using $\tr(p_t)=G_t$ gives \eqref{eq:mu}. Also $\Psi_t(1)=\tr(p_t^2)=\tr(p_t)=G_t$. The equation for $W$ is linear with norm continuous coefficients, so $W_{t,r}$ exists, is invertible and is jointly norm continuous. Formula \eqref{eq:duhamel} is variation of constants: the solution of $z'=-G_tz-zG_t$ with value $z_r$ at time $r$ is $W_{t,r}z_rW_{t,r}^*$. It is a linear Volterra equation for $y$ with bounded kernel on each interval $[0,T]$. So its Picard iterates, starting from $W_{t,0}y_0W_{t,0}^*$, converge uniformly on $[0,T]$ to the solution. If $y_0\ge0$, all iterates are positive because $\Psi_r$ is a positive map, and so $y_t\ge0$. The constant function $1$ solves the linear equation because $2\Psi_t(1)=2G_t$. By \eqref{eq:mu} so does $\mu_t$. Hence $y_t=\norm{\mu_0}\pm\mu_t$ solves it with $y_0\ge0$, and $\norm{\mu_t}\le\norm{\mu_0}$. The same applies from any starting time.
\end{proof}

\begin{proposition}[Uniform decrease]\label{prop:decrease}
Let $0<\delta<1$ with $1/\delta\notin\Z$ and let $t>0$. There is $\kappa=\kappa(\delta,t)>0$ such that for every unital $C^*$-algebra $D$ and every projection $p\in M_2(D)$,
\[
\norm{\mu(p)}\le\delta+\kappa\quad\Longrightarrow\quad\norm{\mu(p_t)}\le\delta-\kappa .
\]
\end{proposition}
\begin{proof}
Suppose not. Then for each $j$ there are $D_j$ and a projection $p_j\in M_2(D_j)$ with $\norm{\mu(p_j)}\le\delta+\frac1j$ and $\norm{\mu((p_j)_t)}>\delta-\frac1j$. Let $D=\prod_jD_j/\bigoplus_jD_j$ and let $p\in M_2(D)$ be the class of $(p_j)_j$. The flow in $\prod_jD_j$ is computed coordinatewise, by naturality under the coordinate projections. So, by naturality under the quotient map, $p_t$ is the class of $((p_j)_t)_j$. So $\norm{\mu(p)}\le\delta$ and $\norm{\mu(p_t)}\ge\delta$, and by Lemma~\ref{lem:ucp} both norms equal $\delta$.

Choose a state $\varphi$ of $D$ with $\varphi(\mu(p_t))=\pm\delta$. We have $F_1(1-q)=-F_1(q)$ for projections $q$, so $(1-p)_t=1-p_t$. Replacing $p$ by $1-p$ if necessary, we may assume $\varphi(\mu(p_t))=\delta$. Let $y_s=\delta-\mu(p_s)$ for $0\le s\le t$. Then $y_0\ge0$, $y$ solves the linear equation of Lemma~\ref{lem:ucp}, and $\varphi(y_t)=0$. Let $L\ge0$. Substituting \eqref{eq:duhamel} into itself $L$ times writes $y_t$ as a sum of $L+1$ iterated integrals in $y_0$ and a remainder containing $y_{r}$. All of them are positive, since $y_0\ge0$, $y_r\ge0$ and every $\Psi_r$ is positive. One of them is
\[
2^L\int_{0\le r_1\le\dots\le r_L\le t}W_{t,r_L}\Psi_{r_L}\Bigl(W_{r_L,r_{L-1}}\Psi_{r_{L-1}}\bigl(\cdots\Psi_{r_1}(W_{r_1,0}\,y_0\,W_{r_1,0}^*)\cdots\bigr)W_{r_L,r_{L-1}}^*\Bigr)W_{t,r_L}^*\,dr_1\cdots dr_L .
\]
The integrand is positive and norm continuous on the simplex, and $\varphi$ of the integral is $0$. Since $t>0$, the simplex is the closure of its interior, so $\varphi$ of the integrand vanishes at every point, in particular at $r_1=\dots=r_L=0$. With $\omega=\varphi(W_{t,0}\,\cdot\,W_{t,0}^*)$ this says
\[
\omega\bigl(\Psi_0^L(y_0)\bigr)=0\qquad(L=0,1,2,\dots).
\]
The positive functional $\omega$ is nonzero because $W_{t,0}W_{t,0}^*$ is invertible. Let $(\pi,H,\xi)$ be its GNS triple. Now $\Psi_0^L(y_0)=\sum_ww^*y_0w$, where $w$ runs over all products of $L$ entries of $p$. So $\pi(y_0^{1/2}w)\xi=0$ for every such product $w$ and every $L\ge0$. The set of entries of $p$ is self-adjoint. So the span of these products is dense in $B=C^*(1,p_{ij})$, and $\pi(y_0)$ vanishes on $K=\overline{\pi(B)\xi}\neq0$. The space $K$ is invariant under the $C^*$-algebra $\pi(B)$, hence reducing. Restricting to $K$ gives a projection in $M_2(B(K))$ with $\mu=\delta1$. This contradicts Lemma~\ref{lem:critical}.
\end{proof}

\section{Semiprojectivity}

\begin{lemma}[One step]\label{lem:step}
Let $0<\delta<1$ with $1/\delta\notin\Z$, let $0<t\le1$ and $\kappa=\kappa(\delta,t)$ as in Proposition~\ref{prop:decrease}, and let $\kappa'>0$. Let $I$ be a closed ideal in a unital $C^*$-algebra $C$ and let $p\in M_2(C)$ be a projection such that
\[
\norm{\mu(p)}\le\delta+\kappa\quad\text{and}\quad\norm{\mu(p)+I}\le\delta .
\]
Then there is a projection $p'\in M_2(C)$ with
\[
p'-p\in M_2(I),\qquad\norm{p'-p}\le t,\qquad\norm{\mu(p')}\le\delta+\kappa' .
\]
\end{lemma}
\begin{proof}
For $e\in I$ with $0\le e\le1$ let $p^{e}$ be the solution of \eqref{eq:flow} with $\tau=te$ at time $s=1$. By Lemma~\ref{lem:flow}, $p^e$ is a projection with $p^e-p\in M_2(I)$ and $\norm{p^e-p}\le t$. Let $z=(|\mu(p)|-\delta)_+$. The second assumption says $z\in I$. We claim that there is $\eta>0$, depending only on $\delta,t,\kappa,\kappa'$, such that $\norm{\mu(p^e)}\le\delta+\kappa'$ as soon as
\begin{equation}\label{eq:qc}
\norm{[e,p_{ij}]}\le\eta\ \ (i,j=1,2)\qquad\text{and}\qquad\norm{(1-e)z}\le\eta .
\end{equation}
This proves the lemma, because along a quasicentral approximate unit $(e_\nu)$ of $I$ in $C$, with $0\le e_\nu\le1$, we have $\norm{[e_\nu,p_{ij}]}\to0$ and, since $z\in I$, also $\norm{(1-e_\nu)z}\to0$. So \eqref{eq:qc} holds for some $e=e_\nu$. The algebra $C$ need not be separable.

Suppose the claim fails. Then for each $j$ there are a unital $C^*$-algebra $D_j$, a projection $p_j\in M_2(D_j)$ with $\norm{\mu(p_j)}\le\delta+\kappa$, and $e_j\in D_j$ with $0\le e_j\le1$, such that \eqref{eq:qc} holds with $\eta=\frac1j$ and $z_j=(|\mu(p_j)|-\delta)_+$, but $\norm{\mu(p_j^{e_j})}>\delta+\kappa'$. Let $D=\prod_jD_j/\bigoplus_jD_j$ and let $p,e,z$ be the classes of $(p_j),(e_j),(z_j)$. By naturality the class of $(p_j^{e_j})_j$ is $p^{e}$, the time-one solution in $D$ with $\tau=te$. So
\begin{equation}\label{eq:contra}
\norm{\mu(p^e)}\ge\delta+\kappa' .
\end{equation}
In $D$ we have $[e,p_{ij}]=0$, $z=(|\mu(p)|-\delta)_+$, $(1-e)z=0$ and $\norm{\mu(p)}\le\delta+\kappa$. Let $E=C^*(1,e,p_{ij})\subseteq D$. Then $e$ is central in $E$, and $p^e\in M_2(E)$ by uniqueness, since \eqref{eq:flow} can be solved in $M_2(E)$. Let $\pi$ be an irreducible representation of $E$. Then $\pi(e)=\lambda1$ with $\lambda\in[0,1]$, and by Lemma~\ref{lem:flow} $\pi(p^e)=\pi(p)_{t\lambda}$.
\begin{itemize}
\item If $\lambda=1$, then $\norm{\mu(\pi(p)_t)}\le\delta$ by Proposition~\ref{prop:decrease}, since $\norm{\mu(\pi(p))}\le\delta+\kappa$.
\item If $\lambda<1$, then $(1-\lambda)\pi(z)=0$ gives $\pi(z)=0$, that is, $\norm{\mu(\pi(p))}\le\delta$. So $\norm{\mu(\pi(p)_{t\lambda})}\le\delta$ by Lemma~\ref{lem:ucp}.
\end{itemize}
So $\norm{\pi(\mu(p^e))}\le\delta$ for every irreducible $\pi$, and $\norm{\mu(p^e)}\le\delta$. This contradicts \eqref{eq:contra}.
\end{proof}

\begin{theorem}\label{thm:lift}
Let $0<\delta<1$ with $1/\delta\notin\Z$. There is $\kappa_0>0$, depending only on $\delta$, with the following property. Let $I$ be a closed ideal in a unital $C^*$-algebra $C$, and let $p\in M_2(C)$ be a projection with $\norm{\mu(p)}\le\delta+\kappa_0$ and $\norm{\mu(p)+I}\le\delta$. Then there is a projection $\tilde p\in M_2(C)$ with $\tilde p-p\in M_2(I)$ and $\norm{\mu(\tilde p)}\le\delta$.
\end{theorem}
\begin{proof}
Let $t_k=2^{-k}$ and $\kappa_k=\min\{\kappa(\delta,t_k),2^{-k}\}$ for $k\ge0$. Proposition~\ref{prop:decrease} for $t=t_k$ remains true with $\kappa_k$ in place of $\kappa(\delta,t_k)$. Put $p^{(0)}=p$. Given a projection $p^{(k)}$ with $p^{(k)}-p\in M_2(I)$ and $\norm{\mu(p^{(k)})}\le\delta+\kappa_k$, Lemma~\ref{lem:step} with $t=t_k$, $\kappa=\kappa_k$ and $\kappa'=\kappa_{k+1}$ gives a projection $p^{(k+1)}$ with
\[
p^{(k+1)}-p\in M_2(I),\qquad\norm{p^{(k+1)}-p^{(k)}}\le2^{-k},\qquad\norm{\mu(p^{(k+1)})}\le\delta+\kappa_{k+1}.
\]
The sequence converges to a projection $\tilde p$ with $\tilde p-p\in M_2(I)$ and $\norm{\mu(\tilde p)}\le\lim_k(\delta+\kappa_k)=\delta$.
\end{proof}

\begin{proof}[Proof of the Main Theorem, parts \textup{(a)} and \textup{(b)}]
Let $I_1\subseteq I_2\subseteq\cdots$ be closed ideals of a $C^*$-algebra $C$, let $I=\overline{\bigcup_nI_n}$, and let $\sigma\colon S_\delta\to C/I$ be a $*$-homomorphism. If $\sigma=0$, take $\psi=0$. Otherwise $\sigma(1)$ is a nonzero projection. Since $\C$ is semiprojective, $\sigma(1)$ lifts to a projection $f\in C/I_n$ for some $n$. Replacing $C$ by $f(C/I_n)f$ and the ideals $I_m$, $m\ge n$, by $f(I_m/I_n)f$, we may assume that $C$ and $\sigma$ are unital; here we use that $f(C/I_n)f/f(I/I_n)f$ is the corner $\sigma(1)(C/I)\sigma(1)$, that $f(I/I_n)f$ is the closure of $\bigcup_mf(I_m/I_n)f$, and that a lift into a corner is a lift. Let $\bar p\in M_2(C/I)$ be the image under $\sigma$ of the universal projection. Again by semiprojectivity of $\C$, applied to $M_2(C)$ and the ideals $M_2(I_n)$, there are $n$ and a projection $P\in M_2(C/I_n)$ that lifts $\bar p$. For $m\ge n$ let $P_m$ be its image in $M_2(C/I_m)$. Then $\norm{\mu(P_m)}$ decreases to $\norm{\mu(\bar p)}\le\delta$ as $m\to\infty$. So there is $m$ with $\norm{\mu(P_m)}\le\delta+\kappa_0$, where $\kappa_0$ is the constant of Theorem~\ref{thm:lift}. Apply that theorem to the algebra $C/I_m$, the ideal $I/I_m$ and the projection $P_m$. The resulting projection $\tilde P\in M_2(C/I_m)$ lifts $\bar p$ and satisfies $\norm{\mu(\tilde P)}\le\delta$. So it defines a unital $*$-homomorphism $\psi\colon S_\delta\to C/I_m$ that lifts $\sigma$. This proves (a). Part (b) follows from (a) and Lemma~\ref{lem:limit}, since $1/\delta_n=n+\frac12\notin\Z$.
\end{proof}

The same estimate shows that nothing happens between critical levels.

\begin{proposition}
Let $n\ge1$ and $\frac1{n+1}<\delta'<\delta<\frac1n$. Then the canonical surjection $S_\delta\to S_{\delta'}$ is a homotopy equivalence.
\end{proposition}
\begin{proof}
For $x\in[\delta',\delta]$ let $\kappa_x=\kappa(x,1)$. Finitely many of the intervals $(x-\frac12\kappa_x,x+\frac12\kappa_x)$ cover $[\delta',\delta]$. Let $\varepsilon>0$ be the least of the corresponding numbers $\frac12\kappa_x$. If $\norm{\mu(q)}\in[\delta',\delta]$ for a projection $q$, choose such an interval containing $\norm{\mu(q)}$. Then $\norm{\mu(q_1)}\le x-\kappa_x\le\norm{\mu(q)}-\varepsilon$. So there is an integer $T$, independent of $D$ and $p$, such that $\norm{\mu(p)}\le\delta$ implies $\norm{\mu(p_T)}\le\delta'$. Applied to the universal projection $p$ of $S_\delta$, this gives a unital $*$-homomorphism $\beta\colon S_{\delta'}\to S_\delta$ that sends the universal projection to $p_T$. By naturality, both compositions of $\beta$ with the canonical surjection send the universal projection to its image under the flow for time $T$. The paths $(p_s)_{0\le s\le T}$ respect the norm bounds by Lemma~\ref{lem:ucp}, so they define homotopies from the identity maps to these compositions.
\end{proof}

For matrices one can say exactly how small $\mu(p)$ can be. If $p\in M_2(M_k(\C))$ has rank $k+m$, then $\mu(p)$ has trace $m$, so $\norm{\mu(p)}\ge|m|/k$. The true bound jumps along the critical levels. This explains why projections with $|m|/k$ close to a non-critical $\delta$ do not obstruct part (a).

\begin{proposition}
Let $k\ge1$ and $0<|m|\le k$. Among all projections $p\in M_2(M_k(\C))$ of rank $k+m$, the minimum of $\norm{\mu(p)}$ is $1/\lfloor k/|m|\rfloor$.
\end{proposition}
\begin{proof}
Replacing $p$ by $1-p$ if necessary, let $m>0$. Let $p$ have rank $k+m$, put $d=\norm{\mu(p)}$ and $r=k-m$. Then $1-p$ has rank $r$. So $1-p=VV^*$ for an isometry $V=\begin{psmallmatrix}A\\B\end{psmallmatrix}$ with $k\times r$ blocks, $A^*A+B^*B=1$, and $AA^*+BB^*=\tr(1-p)=1-\mu(p)$. Let $\lambda_1\ge\dots\ge\lambda_r$ be the eigenvalues of $A^*A$, and put $\lambda_i=0$ for $r<i\le k$. Then $\lambda_1,\dots,\lambda_k$ are the eigenvalues of $AA^*$ in decreasing order. The eigenvalues of $BB^*$ are $1-\lambda_1,\dots,1-\lambda_r$ and $m$ zeros. Since $AA^*\ge(1-d)1-BB^*$, comparison of the ordered eigenvalues gives
\[
\lambda_i\ge1-d\quad(1\le i\le m),\qquad\lambda_{m+i}\ge\lambda_i-d\quad(1\le i\le r).
\]
Write $k=nm+l$ with $n=\lfloor k/m\rfloor$ and $0\le l<m$, so that $r=(n-1)m+l$. Starting from $\lambda_{l+1}\ge1-d$ and applying the second inequality $n-1$ times, we get $0=\lambda_{r+1}\ge1-nd$. So $d\ge1/n$.

For equality take the direct sum of $m-l$ projections as in Lemma~\ref{lem:critical} over $M_n$ and $l$ such projections over $M_{n+1}$, where for $n=1$ the projection over $M_1$ is $p=1$. It lies in $M_2(M_k)$ because $(m-l)n+l(n+1)=k$. Since $\mu$ has trace $1$ on each summand, its rank is $k+m$, and $\norm{\mu(p)}=1/n$.
\end{proof}

\section{Consequences and limits of the method}

\begin{proof}[Proof of the Main Theorem, part \textup{(c)}]
We use three results on separable $C^*$-algebras. First, $A$ has a strong shape system if and only if its minimal unitization has one \cite[Proposition 4.1]{Thi19}. Second, homotopy equivalent algebras are shape equivalent \cite[Corollary 4.11]{Bla85}, and if one of two shape equivalent algebras has a strong shape system, then so does the other \cite[Corollary 4.5]{Thi19}. Third, the class of algebras with a strong shape system is closed under finite direct sums \cite[Theorem 4.9(1)]{Thi19}.

By part (b) and the first result, $C_0(\R^2)$ has a strong shape system. The algebra $C_0(\R)$ is semiprojective, because its unitization $C(\mathbb T)$ is \cite[Theorem 14.1.7]{Lor97}. Let $Y$ be a wedge of $k$ circles and $l$ two-spheres. If $k+l>0$, then removing the wedge point from $Y$ leaves the disjoint union of $k$ open arcs and $l$ open discs. So $Y$ is the one-point compactification of this union, and $C(Y)$ is the unitization of $C_0(\R)^{k}\oplus C_0(\R^2)^{l}$. Hence $C(Y)$ has a strong shape system. If $k+l=0$, then $C(Y)=\C$. If the components $X_i$ of $X$ are homotopy equivalent to such wedges $Y_i$, then $C(X)=\bigoplus_iC(X_i)$ is homotopy equivalent to $\bigoplus_iC(Y_i)$, and the claim follows.

Let $X$ be a finite simply connected CW complex of dimension at most two. Then $H_2(X)$ is free of finite rank $l$ and $\pi_2(X)\cong H_2(X)$ by Hurewicz. Maps $S^2\to X$ that represent a basis define a map $\bigvee^lS^2\to X$ which is an isomorphism on homology. By Whitehead's theorem it is a homotopy equivalence.
\end{proof}

More generally, by a theorem of Wall \cite[Proposition 3.3]{Wall} every finite connected two-dimensional CW complex with free fundamental group is homotopy equivalent to a finite wedge of circles and two-spheres. So part (c) covers these complexes as well.

\begin{corollary}
Let $\pi\colon E\to B$ be a surjective $*$-homomorphism. Then the pair $(C(S^2),\pi)$ has the asymptotic homotopy lifting property of Carri\'on and Schafhauser.
\end{corollary}
\begin{proof}
This is \cite[Theorem A]{CS} for $C(S^2)$, which applies by part (b) of the Main Theorem.
\end{proof}

\begin{proof}[Proof of the Main Theorem, part \textup{(d)}]
Let $\Gamma=(\Z/2)*\Z$, and let $s=s^*$ and $w$ be the canonical unitary generators of the full group $C^*$-algebra $B=C^*(\Gamma)$. Choose $0<\varepsilon<\min\{\delta,1\}$, and put $h=\varepsilon s$ and
\[
u=\begin{pmatrix}h&\sqrt{1-\varepsilon^2}\,w\\\sqrt{1-\varepsilon^2}\,w^*&-w^*hw\end{pmatrix},\qquad p=\tfrac12(1+u).
\]
Since $h^2=\varepsilon^2$, a direct computation gives $u=u^*$ and $u^2=1$. So $p$ is a projection, and $\mu(p)=\frac12(h-w^*hw)$ has norm at most $\varepsilon\le\delta$. The entries of $p$ generate $B$. So there is a surjection $\rho\colon S_\delta\to B$.

Next we embed $B$ into $M_2(S_\delta)$. Let $a=a^*$ and $b$ be contractions in $S_\delta$ with $\rho(a)=s$ and $\rho(b)=w$. Then
\[
S=\begin{pmatrix}a&(1-a^2)^{1/2}\\(1-a^2)^{1/2}&-a\end{pmatrix},\qquad
V=\begin{pmatrix}b&(1-bb^*)^{1/2}\\(1-b^*b)^{1/2}&-b^*\end{pmatrix}
\]
are unitaries in $M_2(S_\delta)$, and $S=S^*$. So there is a $*$-homomorphism $j\colon B\to M_2(S_\delta)$ with $j(s)=S$ and $j(w)=V$. Applying $\rho$ entrywise gives $\operatorname{diag}(s,-s)$ and $\operatorname{diag}(w,-w^*)$. So the upper left corner of $\rho^{(2)}(j(x))$ is $x$ for every $x\in B$, and $j$ is injective.

The elements $w$ and $sws$ generate a free subgroup $F_2\subseteq\Gamma$, so $C^*(F_2)\subseteq B$. The algebra $C^*(F_2)$ is not exact \cite{Was}. If $S_\delta$ were exact, then so would be $M_2(S_\delta)$ and its subalgebra $j(B)\cong B$, and hence $C^*(F_2)$. So $S_\delta$ is not exact. Nuclear $C^*$-algebras are exact.
\end{proof}

\begin{question}
Is $C(S^2)$ an inductive limit of semiprojective nuclear $C^*$-algebras?
\end{question}
\begin{question}
Does $C(\mathbb T^2)$ have a strong shape system? What about $C(S^d)$ for $d\ge3$?
\end{question}
\begin{question}
Is $S_{1/n}$ semiprojective for $n\ge2$?
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}